\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,margin=1.14in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,63,100}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Approximation by Matchings Circuits: Signed Path Certificates and the Vamos Distance},pdfauthor={Junho Yeo},pdfsubject={Completely positive matrices, moment criteria and quantitative separation}}
\newtheorem{principal}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\V}{\mathcal V}
\newcommand{\C}{\mathcal C}
\newcommand{\K}{\mathcal K}
\newcommand{\I}{\mathcal I}

\newcommand{\E}{\mathbb E}
\newcommand{\tv}{d_{\mathrm{TV}}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\tr}{\mathsf T}

\newcommand{\sym}{\operatorname{sym}}
\newcommand{\Rec}{\mathcal R}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\title[Signed path certificates and the V\'amos distance]{Approximation by Matchings Circuits:\\
Signed Path Certificates and the V\'amos Distance}
\author{Junho Yeo}
\address{Independent Researcher}
\email{\href{mailto:i@junho.io}{i@junho.io}}
\urladdr{\url{https://orcid.org/0009-0005-7827-6941}}
\date{22 December 2026}
\begin{abstract}
We prove that the infimum total variation distance from the uniform
V\'amos basis law to laws of nonnegative matchings circuits is strictly
greater than $6/325$, improving the previous lower bound $1/208$.
The circuits may be nonplanar and their order is unrestricted.
The proof records the endpoint colors of alternating paths in a pair
of matchings. Prescribing several disjoint paths gives completely positive
matrices that must all come from the same table of record weights.
An integer certificate combines these constraints with bounds on the
deficit of each basis probability.
We also realize the previous upper-bound signature on sixteen vertices
instead of twenty and prove optimality under two event-mass constraints.
For pair laws with at most four active parallel classes, quartet inequalities
suffice for exact realization, and $k$ such classes require exactly
$2k-2$ vertices. For arbitrary finite
terminal sets we give a countable moment criterion and a recurrence for
its moments. The main distance bounds are verified in Lean.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

When two matchings cover every internal vertex, their superposition
pairs the terminals on which their boundary sets differ. Switching colors on a path gives a
second pair of matchings of the same product weight. This observation
leads to a natural necessary condition on the boundary law: its products
must split into nonnegative terms invariant under the switches.
For the uniform law on the bases of the V\'amos matroid such a splitting
exists, yet no matchings circuit can even approximate the law arbitrarily
well \cite{ercan,yeo}. How much error must every circuit incur?

A useful distinction is between switching a path and deleting it.
Switching explains why two entries in a decomposition are equal.
Deleting a prescribed collection of paths leaves \emph{the same graph}
for both colors. The two remaining matchings are then independent
completions on that graph. We use the resulting matrix constraints for
many prescriptions simultaneously, including both possible relations
between the endpoint colors. The constraint that these matrices share
one table of weights is central to the quantitative bound.

\subsection{Model and main result}
A \emph{matchings circuit} consists of a finite undirected graph with
an outgoing edge, or port, for each label in a finite set $E$.
Each port has just one incident vertex; different ports may share it.
Internal edges and ports have nonnegative real weights. A vertex $v$
has fugacity $\lambda_v\ge0$. The weight of a matching is the product
of its edge weights and the fugacities of all uncovered vertices.
The signature $f(S)$ sums these weights over matchings using precisely
the ports in $S\subseteq E$. We count graph vertices, not external
endpoints of ports. We allow zero weights and impose no planarity or
size restriction.

Let $\C_E$ be the set of laws $f/\sum_S f(S)$ for nonzero signatures,
and let $\K_E$ be the coefficientwise closure of nonnegative multiples
of signatures. For probabilities $p,q$ on $2^E$ put
\[
 \tv(p,q)=\tfrac12\sum_{S\subseteq E}|p(S)-q(S)|
         =1-\sum_{S\subseteq E}\min\{p(S),q(S)\}.
\]
The mass-one slice of $\K_E$ is $\overline{\C_E}$: in a sequence of
scaled signatures converging to a law, the masses tend to one, so we
may normalize the nonzero tail. All closures of laws below are in total
variation, equivalently coordinatewise. A circuit is normalized over
\emph{all} boundary sets, even when the target is homogeneous.

Write $12$ for $\{1,2\}$ and similarly for other strings. Define
\[
 \V=\binom{[8]}4\setminus\{1234,1256,1278,3456,3478\},\qquad
 b=\ind_{\V},\qquad \nu=b/65 .
\]
In particular $5678$ is a basis. Let
$\varepsilon_{\V}=\inf_{p\in\C_{[8]}}\tv(p,\nu)$.

\begin{principal}[V\'amos distance]\label{thm:distance}
For eight distinct terminals,
\begin{equation}\label{eq:distance}
 \frac{6}{325}<\varepsilon_{\V}\le\frac{2\sqrt{46}-11}{65}.
\end{equation}
A bipartite circuit on sixteen vertices, with zero fugacities, realizes
the entire unnormalized signature of the twenty-vertex construction
in \cite[Proposition~20]{yeo}.
\end{principal}

The lower endpoint is $96/25$ times the bound $1/208$ in
\cite[Theorem~F]{yeo}. The upper endpoint is unchanged.
The distinction between an infimum and an individual error matters:
we exclude a closed ball from the closure of the circuit laws.
An exact minimum under two constraints on event probabilities is proved
in Section~\ref{sec:upper}. Neither global optimality of the upper
construction nor its minimal order is asserted.

\subsection{Two questions about closure}
The proof of Theorem~\ref{thm:distance} gives a finite family of
necessary conditions for any fixed number of terminals. We give two
complementary results about sufficiency. For laws supported on pairs,
Section~\ref{sec:quartet} gives a direct construction on at most six
vertices when there are at most four active parallel classes. The
number of labels within a class is arbitrary. In Section~\ref{sec:mom}
we use a single probability measure for all targets of a given arity.
Every open accuracy requirement that is attainable has a witness in
one of its scalar moments. We compute the moments by a partition
recurrence for copies of the matching sum. This criterion has unbounded
quantifiers and does not supply a finite decision procedure.

\subsection{Earlier work}
McQuillan introduced windability and proved that matchings circuits are
windable \cite[Definition~2 and Lemma~28]{mcq}. Ercan
\cite[Theorems~1.1 and 4.1]{ercan} proved that $b$ is even-windable
but no matchings circuit has exactly its support, and obtained an
approximation obstruction for each fixed topology. Question~6.1 there
allows the topology to grow at a fixed field. The sharp error $1/10$
in \cite[Theorem~5.1]{ercan} is for subset ranks, not for probabilities.
The first paper \cite[Theorem~F]{yeo} gives a positive uniform TV bound
and its amplification. The question here is how to make that bound
larger.

Fulmek \cite[Section~3.1]{ful} distinguishes same and opposite
endpoint colors and switches several disjoint paths in the proof of
a Pfaffian identity. Path deletion in the matching polynomial goes back to Heilmann and Lieb
\cite[Theorem~6.3]{hl}; the failure of a sum-of-squares test for the
V\'amos polynomial is due to Kummer, Plaumann and Vinzant
\cite[Example~5.11]{kpv}. For the qualitative connection see
\cite[Section~3.3]{yeo}. In planar bipartite networks, Kenyon and
Wilson \cite{kw} study double-dimer boundary pairings, and Lam
\cite[Theorem~3.1]{lam} expands products using a common boundary set
and compatible noncrossing pairings. Here paths need not respect a
planar order. We build on the path Gram matrices and residual kernels
of \cite[Lemmas~5, 6, 14 and 15]{yeo}. We retain the full signed
pairing and impose simultaneous matrix tests on its partial pairings.
This provides the coefficients of a single quadratic separator.

Cai and Liu \cite[Theorem~15]{cl} classify four-terminal
nonnegative perfect-matching signatures of fixed parity. Our
four-class result uses the degree-two special case, in the sense
that we reduce to this case and give a direct two-row realization.
The moment test uses the classical full-support principle; compare
Lasserre \cite[Theorem~3.2]{lass}. The model-specific part is the
construction of a reference distribution with computable moments.

\section{One record table for all marked paths}\label{sec:records}

Let $\I=\{S\subseteq E:|S|\equiv0\pmod2\}$. For a vector $f$ write
$f_{\ev}$ for the restriction to $\I$. We first explain why quadratic
inequalities on this restriction apply to general circuits.

\begin{lemma}[Parity projection, cf.\ {\cite[Lemma~26]{mcq}}]\label{lem:parity}
The vector equal to $f$ on $\I$ and zero elsewhere is the signature
of a zero-fugacity circuit whenever $f$ is a circuit signature.
If $p$ is a law and $p(\I)>0$, then for every law $q$ supported on
$\I$,
\[
 \tv\bigl(p(\,\cdot\mid\I),q\bigr)\le \tv(p,q).
\]
\end{lemma}
\begin{proof}
Order the vertices $v_1,\ldots,v_n$. At each $v_i$ attach a unit
triangle $a_i b_i c_i$ by the edge $v_i a_i$ of weight
$\lambda_{v_i}$, and add unit edges $c_i b_{i+1}$ for $i<n$.
Set all fugacities to zero. Fix an original matching. Each formerly
uncovered vertex must use its attachment edge; all other attachment
edges are unavailable. In triangle $i$ the remaining piece is then
$b_i,c_i$ or $b_i,a_i,c_i$. In the latter case the shortcut $b_ic_i$
cannot be used because it would strand $a_i$. The remaining problem
is a single path. Its number of vertices has the parity of the original
boundary: the enlarged graph has $4n$ vertices, and internal matching
edges cover two vertices each. Thus there is exactly one completion
for even boundaries and none for odd ones, with the correct weight.
The empty graph needs no modification. For the last assertion,
normalizing on $\I$ can only increase the overlap with $q$.
\end{proof}

There is no analogous reduction here to boundary size four. For
example, put unit ports on four vertices with internal unit edges
$12,34$ and fugacities zero. The signature polynomial is
$(1+z_1z_2)(1+z_3z_4)$. Its degree-two part violates the quartet
inequality proved in Section~\ref{sec:quartet}.

\subsection{Records and marks}
Superpose a red and a blue matching of positive weight in a circuit
with zero fugacities. Regard each port as an edge to a separate
external endpoint. Each internal vertex is covered in each color.
Doubled edges, alternating cycles and alternating paths result. For
red boundary $S$ and blue boundary $T$, the common ports
$c=S\cap T$ are doubled. The paths pair $S\triangle T$. Give a pair
sign $+$ when its endpoints have opposite colors and sign $-$ when
they have the same color. A \emph{record} $\rho=(c,L)$ consists of
the common set and this signed pairing. We retain no information
about the cycles. The signs encode colors; all weights are nonnegative.

A \emph{mark} $m$ is a set of disjoint signed pairs. Write $D_m$ for
its endpoints and $p_m$ for the number of positive pairs modulo two.
The possible residual boundary indices for the even problem are
\[
 \I_m=\{U\subseteq E\setminus D_m: |U|\equiv p_m\pmod2\}.
\]
Indeed, each positive pair uses one port of each color, and a negative
pair uses zero or two of each. For $U,V\in\I_m$ let $\Rec_m(U,V)$
consist of the following records. Pair $U\triangle V$ arbitrarily,
giving a pair sign $+$ exactly when it has one endpoint in $U$;
adjoin $m$ to these pairs and set $c=U\cap V$. For the empty mark
this is the usual compatibility relation for $(U,V)$. Every record
under discussion is compatible with some pair of even inputs.

\begin{example}\label{ex:four}
For $S=12$ and $T=34$ the common set is empty and there are three
records, with signed pairings
\[
 \{12^-,34^-\},\qquad \{13^+,24^+\},\qquad \{14^+,23^+\}.
\]
For the mark $\{13^+\}$ and residual boundaries $\{2\},\{4\}$,
only the middle record enters. The same record enters the block for
$\{24^+\}$ at $\{1\},\{3\}$. Its weight cannot be chosen separately
in the two blocks.
\end{example}

Call a symmetric matrix \emph{completely positive} if it is a finite sum
of matrices $zz^\tr$ with $z$ entrywise nonnegative.

\begin{principal}[Simultaneous path matrices]\label{thm:record}
For every $f\in\K_E$ there are nonnegative numbers $d_\rho$ such that
\begin{equation}\label{eq:wind}
 f(S)f(T)=\sum_{\rho\in\Rec_\varnothing(S,T)}d_\rho
 \qquad(S,T\in\I),
\end{equation}
and, for every mark $m$, the matrix
\begin{equation}\label{eq:marked}
 K_m(U,V)=\sum_{\rho\in\Rec_m(U,V)}d_\rho
 \qquad(U,V\in\I_m)
\end{equation}
is completely positive. All equations use the same $d_\rho$.
\end{principal}

\begin{proof}
First take an actual signature, using Lemma~\ref{lem:parity}.
For each record fix a coloring of its endpoints consistent with its
signs, for example red at the smaller endpoint of each pair.
Let $d_\rho$ be the sum of product weights of ordered matching pairs
with this record and coloring. Switching colors on any one of the
specified paths is a weight-preserving involution. These switches
can be made independently, so every compatible coloring yields
the same sum. For fixed $S,T$ each compatible record has just one
coloring giving these boundaries. This proves \eqref{eq:wind} without
a multiplicity factor.

Now fix the coloring of the marked endpoints. Sum over tuples $P$
of disjoint paths realizing these marks, one path for each prescribed
pair, including its two ports. Every vertex along such a path, except
the external endpoints, is already covered in both colors. Delete
these internal vertices and all marked ports. Let $z_P(U)$ be the
remaining signature, interpreted as zero if a requested port has
lost its incident vertex. Let $w(P)$ be the product of the edge
weights of the paths. The completions of the two colors are independent:
\begin{equation}\label{eq:gram}
 K_m(U,V)=\sum_P w(P)z_P(U)z_P(V).
\end{equation}
Indeed each completion contributes to precisely its residual record
with $m$ adjoined. Conversely the prescribed paths in any contributing
superposition are uniquely determined by their endpoints. This includes
a path consisting of two ports at the same vertex. The right side is a
sum of nonnegative outer products. Scaling a signature by $s\ge0$
scales the table by $s^2$.

Finally take a convergent sequence of scaled signatures. Each
$d_\rho$ is bounded by a product in \eqref{eq:wind} in which it
occurs. There are only finitely many records, so one subsequence
gives a limit table for all marks. Complete positivity is closed in
fixed dimension: its trace-one section is the convex hull of the
compact set of $zz^\tr$ with $z\ge0$ and $\|z\|_2=1$, hence compact.
A limit of trace zero is zero by positive semidefiniteness.
This proves the assertion for $\K_E$.
\end{proof}

\subsection{A dual certificate}
For a matrix $B$ on $\I_m$ define its coefficient at a record by
\begin{equation}\label{eq:coef}
 [B]_m(\rho)=\sum_{U,V\in\I_m}
      B_{UV}\ind\{\rho\in\Rec_m(U,V)\}.
\end{equation}
The sum is over ordered pairs, including the diagonal. A symmetric
matrix $H$ is \emph{copositive} if $u^\tr H u\ge0$ whenever $u\ge0$.

\begin{corollary}\label{cor:cert}
Let $A$ be symmetric on $\I$. For a finite list of marks $m$ take
copositive matrices $H_m$ on $\I_m$. If
\begin{equation}\label{eq:dom}
 [A]_\varnothing(\rho)\ \ge\ \sum_m[H_m]_m(\rho)
 \quad\text{for every record }\rho,
\end{equation}
then $f_{\ev}^\tr A f_{\ev}\ge0$ for every $f\in\K_E$.
\end{corollary}
\begin{proof}
Multiply by $d_\rho$ and sum. By Theorem~\ref{thm:record} the left
side gives $f_{\ev}^\tr A f_{\ev}$ and the right side gives
$\sum_m\ip{H_m}{K_m}$, with the entrywise inner product. Each
summand is nonnegative by complete positivity.
\end{proof}

In the application $H_m=F_m^\tr F_m$, so each summand in the last
proof is a sum of weighted squares $\sum_P w(P)\|F_m z_P\|_2^2$
on actual circuits. The certificate needs only positive
semidefiniteness. There is no assertion that the constraints of
Theorem~\ref{thm:record} characterize all circuit limits.

\section{A quadratic separator for the V\'amos law}\label{sec:lower}

We give both sides of the certificate. The first side proves that a
fixed matrix is nonnegative on the circuit signatures. The second
proves that its quadratic form is strictly negative on a polytope of
probability vectors. The latter test does not refer to graphs.

\subsection{Symmetry of the certificate}
Use the four blocks $12,34,56,78$, divided into the two families
$\{12,34\}$ and $\{56,78\}$. Let $G$ consist of the permutations
preserving this system of blocks and families, with the following
action: a permutation interchanging the families is followed by
complementation of the boundary. There are $2^4\cdot2^2\cdot2=128$
actions. They preserve the even sets and $\V$: the four mixed
forbidden unions are permuted among themselves and the exceptional
forbidden union $1234$ is fixed. On records the same permutation
acts on all labels; complementation changes the common set to its
complement among unpaired labels and leaves all signs unchanged.

For a $G$-invariant symmetric $A$ it suffices to check
\begin{equation}\label{eq:orbit}
 \sum_{\rho\in O}\left([A]_\varnothing(\rho)
             -\sum_m [F_m^\tr F_m]_m(\rho)\right)\ge0
 \qquad\text{for each record orbit }O.
\end{equation}
In fact translating a marked term translates its mark and reindexes
its residual matrix by the permutation, with complementation on the
\emph{unmarked} labels when required. Their number is even, so the
residual parity is preserved. The translated term is again a Gram
test. Averaging the tests over $G$ gives the orbit sum divided by
$|O|$ as the coefficient slack in \eqref{eq:dom}.
This averages inequalities, never the unknown law: the set of circuit
laws is not assumed convex.

\subsection{The closed TV ball}
Hereafter restrict indices to the $128$ even subsets. Keep the symbol
$b$ for the restriction of the target indicator. Set
\[
 T=6/5,\qquad f=65p,\qquad \tau=\tfrac12\|f-b\|_1
\]
for a probability law $p$ on these subsets. Suppose $\tau\le T$.
Use $128$ surplus, $65$ deficit and one unused-budget coordinate:
\begin{equation}\label{eq:q}
 q_{+,S}=(f(S)-b(S))_+/T,\quad
 q_{-,S}=(b(S)-f(S))_+/T,\quad q_*=1-\tau/T .
\end{equation}
The minus indices run only over bases, since outside $\V$ the target
is zero. Write $S_i$ for the set at index $i$, choosing
$S_*=\varnothing$. Let $\sigma_i$ be $1,-1,0$ on the respective
parts, and $\ell_i$ be $1/2,1/2,1$. With $e_S$ a unit coordinate
vector and $Lq=\sum_i\sigma_iq_i e_{S_i}$ we have
\begin{align}
 f&=b+TLq,\qquad q\ge0,\qquad \ell^\tr q=1,\qquad \sigma^\tr q=0,
       \label{eq:balance}\\
 Tq_{-,S}&\le1,\qquad q_{+,S}q_{-,S}=0\quad(S\in\V).
       \label{eq:caps}
\end{align}
Indeed each signed part has sum $\tau/T$. The individual caps in
\eqref{eq:caps} matter here: $T>1$, but no single basis can lose
more than its entire unit of mass.

\begin{lemma}[A test on the TV ball]\label{lem:ball}
Put $a=Ab$, $a_0=b^\tr Ab$ and let $\eta$ be real. Define the symmetric
matrix
\begin{equation}\label{eq:B}
 B_{ij}=(\eta-a_0)\ell_i\ell_j
   -T(\sigma_i a_{S_i}\ell_j+\sigma_j a_{S_j}\ell_i)
   -T^2\sigma_i\sigma_j A_{S_iS_j}.
\end{equation}
Suppose there are a positive semidefinite matrix $P$, a real vector
$u$, and nonnegative $h_{ij}$ for $j$ a minus index, such that
\begin{equation}\label{eq:decomp}
 \begin{split}
 q^\tr Bq={}&q^\tr Pq+(\sigma^\tr q)(u^\tr q)\\
 &+\sum_i\sum_{j\ {\rm minus}}h_{ij}q_i(\ell^\tr q-Tq_j)+q^\tr Nq
 \end{split}
\end{equation}
as an identity of quadratic forms. Assume $N$ is entrywise
nonnegative except possibly at $(+,S),(-,S)$ and the reversed entries.
Then $f^\tr Af\le\eta$ whenever $f\ge0$, $\sum f=65$ and
$\tfrac12\|f-b\|_1\le T$.
\end{lemma}
\begin{proof}
For $q$ defined in \eqref{eq:q}, the right side of \eqref{eq:decomp}
is nonnegative by \eqref{eq:balance}--\eqref{eq:caps}. In particular
the exceptional entries contribute zero. Expanding
$(b+TLq)^\tr A(b+TLq)$ shows that the left side is
$\eta-f^\tr Af$.
\end{proof}

\subsection{The finite computation}
The certificate in the supplement is part of the proof. Its
mathematical contents and exact decoding are specified here and
in Appendix~\ref{sec:replay}. It consists of integers, with $T=6/5$
the only nonintegral input needed for the TV test.

\begin{lemma}[Integer certificate]\label{lem:computation}
There is a symmetric $G$-invariant integer matrix $A$ on the even
subsets of $[8]$ that satisfies \eqref{eq:orbit} and the hypotheses of
Lemma~\ref{lem:ball} with
\[
 b^\tr Ab=-999676652717,\qquad \eta=-881808032 .
\]
\end{lemma}
\begin{proof}[Proof by exact computation]
Use the arrays in \code{lower_cert120exact.json}. The 241 entries
of \code{coeff} give $A$ on unordered pair orbits. For every ordered
pair $S,T$ add $A_{ST}$ to an accumulator for the orbit of each
record in $\Rec_\varnothing(S,T)$. For each entry $(m,F)$ of
\code{squares} and each ordered $U,V\in\I_m$ subtract
$\sum_j F_{jU}F_{jV}$ from the accumulator for each record in
$\Rec_m(U,V)$. All records of the second step also occur in the first.
The resulting 386 sums have minimum $16$. There are 6, 33 and 80
blocks for one, two and three marks respectively, with residual
dimensions 32, 8 and 2. These are marks in two copies of the circuit.

For the second test let $H_{ij}=h_{ij}$ for $j$ a minus index and
$H_{ij}=0$ otherwise, and set $v=H\ind$. In the sole entry of
\code{tv}, \code{caps} gives the nonnegative multipliers, \code{equalities}
gives $u$ and \code{psd} gives 190 integer rows $x$ after expansion.
Take
\[
 P=\frac1{128}\sum_{g\in G}\sum_x(gx)(gx)^\tr,\qquad
 N=B-P-\sym(\sigma u^\tr+v\ell^\tr-TH),
\]
where $\sym(M)=(M+M^\tr)/2$. Thus \eqref{eq:decomp} holds by
construction. For each of the $194^2-2\cdot65=37506$ ordered
nonexceptional entries, the computed inequality is
\[
 12800\,N_{ij}\ \ge\ 512\cdot162119234.
\]
The scale clears the average, symmetrization and both denominators
in \eqref{eq:B}. The checks use integer arithmetic in Lean and an
independent rational calculation by orbits in Python. The latter
also evaluates the least nonexceptional entry as $162119234/25$.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:distance}]
Let $p\in\overline{\C_{[8]}}$. If $p(\I)=0$ its distance is one.
Otherwise take $f=65p_{\ev}/p(\I)$. By Corollary~\ref{cor:cert},
\eqref{eq:orbit} and homogeneity, $f^\tr Af\ge0$. If
$\tv(p,\nu)\le6/325$, then Lemma~\ref{lem:parity} gives
$\tfrac12\|f-b\|_1\le65(6/325)=6/5$. Lemmas~\ref{lem:ball}
and~\ref{lem:computation} now give $f^\tr Af\le-881808032$, a
contradiction. The closure is a nonempty compact subset of the
probability simplex. Its minimum distance equals the infimum over
$\C_{[8]}$ and is attained, proving strictness.
\end{proof}

In particular, an approximant putting mass outside the four-element
layer is covered: the even test retains sizes $0,2,6,8$ and the
projection accounts for all odd sizes.

\begin{corollary}\label{cor:repeat}
For $k\ge1$ and every $p\in\overline{\C_{[k]\times[8]}}$,
\[
 \tv(p,\nu^{\otimes k})\ge
 \max\bigl\{6/325,\ 1-(973/975)^{k/2}\bigr\}.
\]
\end{corollary}
\begin{proof}
Forgetting a port amounts to adding its weight to the fugacity of
its incident vertex. Thus a one-block marginal remains in the
corresponding closure. Marginalization contracts TV, giving the
constant term. The exponential term is \cite[Theorem~F]{yeo};
no independence is assumed of $p$.
\end{proof}

\section{A smaller realization and a restricted minimum}\label{sec:upper}

Put $A=12$, $B=34$, $C=56$, $D=78$ in this section, concatenating
letters for unions. Write $r=(\sqrt{46}-5)/2$, so that
$1/2<r<1$ and $44+20r+4r^2=65$.
We describe the graph explicitly. This also identifies the two events
used for the restricted optimization.

\subsection{Six rows and ten columns}
Take a bipartite graph with edge weights as follows; zeros mean absent
edges. All fugacities vanish. In label order $1,\ldots,8$ put unit
ports on
\[
 b_1,b_2,a_1,a_2,c_1,c_2,d_1,d_2.
\]
The last two columns have no ports.
\begin{equation}\label{eq:graph}
\begin{array}{c|cccccccccc}
 &a_1&a_2&b_1&b_2&c_1&c_2&d_1&d_2&K_A&K_B\\ \hline
 U_A&1&1-r&0&0&0&0&0&0&1&0\\
 U_B&0&0&1&1-r&0&0&0&0&0&1\\
 X&0&r&0&0&r&r&0&0&1&0\\
 Y&0&0&0&r&1&1&0&0&0&1\\
 Z&0&0&0&r&0&0&1&1&0&1\\
 W&0&r&0&0&0&0&r&r&1&0
\end{array}
\end{equation}
A boundary removes the columns whose ports are used. Six remaining
columns are necessary for a perfect matching, so only four-element
boundaries can occur.

\begin{proof}[Proof of the upper assertion in Theorem~\ref{thm:distance}]
Regard $X,Y,Z,W$ also as variables and put
\[
 P=X+W,\qquad Q=Y+Z,\qquad R=rX+Y,\qquad L=Z+rW.
\]
Let $\alpha,\beta,\gamma,\delta$ count the remaining columns in the
$a,b,c,d$ pairs respectively. The raw weight is
\begin{equation}\label{eq:slots}
 r^{\ind_{\alpha=2}+\ind_{\beta=2}}
 [XYZW]P^\alpha Q^\beta R^\gamma L^\delta.
\end{equation}
Indeed, with no $a$-column left, $U_A$ takes $K_A$; with only $a_1$
left, $U_A$ takes $a_1$ and $K_A$ contributes $P$. With only $a_2$
left, the alternatives give $rP+(1-r)P=P$. With both left, $U_A$
takes $a_1$ and the other two columns give $rP^2$. The calculation
for $U_B$ uses $Q$ instead. Extracting the squarefree coefficient
assigns the four remaining rows once each.

For comparison, let $g(S)$ be \eqref{eq:slots} divided by $2r$ with
the four exponents now the counts of \emph{used} labels in $A,B,C,D$.
This is the table in \cite[Proposition~20]{yeo}. For completeness,
the two assignments contributing to $[XYZW]PQRL$ each have weight
$r$, giving $g=1$ on the 16 transversals. The only nonzero unions of
two blocks are $AB,CD$, each of weight $2r$. With one doubled block
the repeated form must use its two distinct variables; expanding the
other forms on the remaining variables gives
\begin{equation}\label{eq:unit}
\begin{array}{c|cccc}
 \text{doubled}\backslash\text{omitted}&A&B&C&D\\\hline
 A& - &1&1&1\\
 B&r^2& - &r&r\\
 C&r&1& - &1\\
 D&r&1&1& -
\end{array}
\end{equation}
with four boundaries per off-diagonal cell. For instance, doubling
$B$ and omitting $A$ leaves $X,W$ after taking $2YZ$ from $Q^2$;
the remaining coefficient is $r^2$, and the prefactor is $r/(2r)$.

Our port order gives the raw signature $2r\,g(\pi([8]\setminus S))$
where $\pi=(1\,3)(2\,4)$. Complementation transposes
\eqref{eq:unit} and $\pi$ interchanges the first two rows and the
first two columns, restoring the table. The two special unions exchange
equal weights and the transversals are preserved. Thus the signature
is $2r\,g(S)$ on all 256 inputs, agreeing before normalization with
\cite[Proposition~20]{yeo}.

The values $1,r,r^2,2r$ have multiplicities $44,16,4,2$. Their
total is $65$. Only $AB$ and $CD$ contribute positive excess over
$b$, by $2r$ and $2r-1$. The error of $g/65$ is therefore
$(4r-1)/65=(2\sqrt{46}-11)/65$.
\end{proof}

\subsection{What a better law must change}
Let $\mathcal D=\{AB,CD\}$ and let $\mathcal U=\{S:g(S)=1\}$,
the 44 unit entries above. The two events are disjoint. Consider
the bounds on a competing law $p$ obtained by testing $\mathcal D$
and $\mathcal D\cup\mathcal U$ alone.

\begin{proposition}\label{prop:opt}
Over all probability laws on $2^{[8]}$ satisfying, for some $a,b'\in[0,1]$,
\begin{equation}\label{eq:event}
 Z=44+10(a+b')+4ab',\qquad
 p(\mathcal D)=\frac{2(a+b')}{Z},\qquad p(\mathcal U)=\frac{44}{Z},
\end{equation}
the minimum TV distance to $\nu$ is $(4r-1)/65$. The minimum is
the same over circuit laws subject to \eqref{eq:event}. Equality
requires $a=b'=r$.
\end{proposition}

The parametrization comes from using $1-a$ and $1-b'$ as the two
cross weights in the original twenty-vertex construction, with
$aP,P,b'Q,Q,R,R,L,L$ as its forms, replacing $r$ by $a$ in $R,L$.
For $a>0$ divide the resulting signature by $2a$. In
\eqref{eq:unit} the entry $r^2$ becomes $ab'$, the other two
nonunit entries in row $B$ become $b'$, and the remaining $r$ entries
become $a$. The unions $AB,CD$ have weights $2b',2a$.
This follows immediately by squarefree extraction as above.
Equation~\eqref{eq:event} allows arbitrary redistribution inside the
three cells; it also makes sense at $a=0$ independently of the graph.

\begin{proof}
Put $q=(a+b')/2$ and $d=\tv(p,\nu)$. Since the target masses of the
two test events are $1/65$ and $45/65$, respectively,
\[
 d\ge 4q/Z-1/65,\qquad
 d\ge (44+4q)/Z-45/65.
\]
Substitute $Z=44+20q+4q^2-(a-b')^2$ and
$65=44+20r+4r^2$. Multiplying the first estimate by $65Z$ for
$q\ge r$ and the second for $q\le r$ gives
\[
\begin{aligned}
 Z(65d-4r+1)&\ge 4(44-4rq)(q-r)+4r(a-b')^2
                    &&(q\ge r),\\
 Z(65d-4r+1)&\ge \bigl(704+176(q+r)+16qr\bigr)(r-q)\\
 &\qquad +(44+4r)(a-b')^2 &&(q\le r).
\end{aligned}
\]
The coefficients are strictly positive. Equality in the proposed
bound therefore forces $q=r$ and $a=b'$. The law of
\eqref{eq:graph} attains the bound and satisfies both equations.
\end{proof}

There is no claim that all circuit laws satisfy \eqref{eq:event}.
A strict improvement of the upper endpoint must escape this set of
two event probabilities.

\section{Pair laws: a sharp order bound and four classes}\label{sec:quartet}

\subsection{The cost of unused ports}
The following elementary support bound will give the exact size of
the circuits in this section. It applies to all ranks and allows
arbitrary nonnegative fugacities.

\begin{lemma}\label{lem:port}
Suppose $T$ is a set of $k$ positive-weight ports at distinct vertices
in a circuit of order $n$. If $S\subseteq T$ is inclusion-maximal
in the support of the signature and $|S|=s$, then $n\ge2k-s$.
\end{lemma}
\begin{proof}
Fix a positive-weight matching with boundary $S$. Of the $k$ port
vertices, $k-s$ are not using their ports. No such vertex can be
uncovered: replacing its monomer by its port would give a strict
extension of $S$. No two can be matched together: replace that edge
by both ports. Each therefore needs a different partner outside the
$k$ vertices. This gives $n-k\ge k-s$.
\end{proof}

\subsection{From marked paths to quartets}
Let $p$ be a probability law supported on pairs in $E$, with
$w_{ij}=p(\{i,j\})$ for $i\ne j$ and $w_{ii}=0$.
A label is active if some entry of its row is positive. Form a graph
on active labels joining distinct $i,j$ when $w_{ij}=0$. Its connected
components will be called classes. Under the inequalities below they
are cliques, so they are exactly the usual parallel classes.
The quartet inequalities are
\begin{equation}\label{eq:triangle}
 w_{ij}w_{k\ell}\le w_{ik}w_{j\ell}+w_{i\ell}w_{jk}
 \quad\text{for all ordered distinct }i,j,k,\ell .
\end{equation}
For distinct $i,j$ the rank-two Rayleigh matrix is indexed by the
remaining labels and has entries
\begin{equation}\label{eq:rayleigh}
 R^{ij}_{k\ell}=
 \tfrac12(w_{ik}w_{j\ell}+w_{i\ell}w_{jk}-w_{ij}w_{k\ell}).
\end{equation}
Its quadratic form is $\partial_i P\,\partial_j P-P\partial_{ij}P$
for $P=\sum_{\{a,b\}}w_{ab}z_a z_b$.

\begin{principal}[Four classes]\label{thm:quartet}
Suppose there are $k\le4$ classes. The following are equivalent:
\begin{enumerate}
\item The quartet inequalities \eqref{eq:triangle} hold.
\item Every $R^{ij}$ is completely positive.
\item $p\in\overline{\C_E}$.
\item $p$ is realized exactly by a circuit on at most six vertices.
\end{enumerate}
When these conditions hold, $2\le k\le4$ and the minimum order
of an exact realization is $2k-2$.
\end{principal}

For four labels, \eqref{eq:triangle} is the pair-supported
specialization of the complementary-product test of Cai and Liu
\cite[Theorem~15]{cl}: the empty-set times full-set product vanishes.
The six-vertex topology is already implicit in
\cite[Lemma~17 and Figure~4]{cl}. The quartet relations and the
weighted simplification \eqref{eq:classes} also appear in the theory
of triangular hyperfields \cite[Definition~4.2, proof of Theorem~5.6
and Lemma~5.8]{bhkl}. Thus realizability follows by combining
known results. We give explicit weights, including the equality cases,
and prove a matching lower bound on the order.

\begin{proof}
The implication (3) to (2) holds without a class bound
\cite[Proposition~13]{yeo}. To see it directly in the present
notation, use Theorem~\ref{thm:record}. On four distinct terminals
the record with two negative pairs has weight zero: it can be
oriented with all four ports red and none blue, giving a zero
product. Thus each of the three complementary pair products is
the sum of two of the three all-positive pairing weights. The
weight with pairs $ij,k\ell$ is the half-difference in
\eqref{eq:rayleigh}. For $k=\ell$ the sole record for $ik,jk$ has
common label $k$ and positive pair $ij$, giving $w_{ik}w_{jk}$.
Consequently $R^{ij}$ is the singleton submatrix of
$K_{\{ij^+\}}$. This proves (2), which gives (1) by entrywise
nonnegativity.

Assume (1). If $w_{ij}=w_{jk}=0$ with $i,j,k$ distinct and active,
choose a positive neighbor $\ell$ of $j$. It is distinct from $i,k$.
Applying \eqref{eq:triangle} to $w_{ik}w_{j\ell}$ gives $w_{ik}=0$.
The classes are therefore cliques with positive weights between them.
There are at least two classes. Choose a representative $p_A$ in each
class $A$. For $i\in A$ and any active $x_0$ outside $A$ put
$c_i=w_{ix_0}/w_{p_A x_0}$. The product involving $w_{i p_A}$ on the
quartet $i,p_A,x_0,x$ vanishes, so the other two products are equal.
Hence $w_{ix}=c_i w_{p_A x}$ for every active $x$ outside $A$,
including the immediate cases $i=p_A$ or $x=x_0$. Applying this in
both classes gives
\begin{equation}\label{eq:classes}
 w_{ij}=c_i c_j W_{AB},\qquad W_{AB}=w_{p_A p_B}
 \quad(i\in A,\ j\in B,\ A\ne B).
\end{equation}
It suffices to realize the quotient and replace its port at $A$ by
one port per member, multiplying its weight by $c_i$. Inactive labels
get zero-weight ports. No two ports at a class vertex can occur together.

Use $k$ column vertices with unit ports and $k-2$ row vertices. All
fugacities vanish. For $k=2$ use no internal edges and give one port
weight $W_{12}$ instead of one. For $k=3$ connect the single row to
each column with the weight of the complementary pair. For $k=4$ write
$q_{ij}$ for the desired quotient weight on the pair complementary
to $ij$. The three products in \eqref{eq:triangle} are unchanged.
For $\{j,k',\ell\}=\{2,3,4\}$ put
\[
 d_{jk'}=\frac{q_{jk'}}{q_{1j}q_{1k'}},\qquad
 t_j=\frac{d_{jk'}+d_{j\ell}-d_{k'\ell}}2 .
\]
All $t_j$ are nonnegative by \eqref{eq:triangle}, after division by
$q_{12}q_{13}q_{14}$. Take the two rows of edge weights to be
\[
 a_1=0,\quad b_1=1,\qquad
 a_j=q_{1j},\quad b_j=q_{1j}t_j\quad(j=2,3,4).
\]
Then $a_i b_j+a_j b_i=q_{ij}$, since $t_i+t_j=d_{ij}$ for $i,j>1$,
$i\ne j$. This permanent is exactly the weight when the complementary
ports are used. The row count forces exactly two ports. This proves
(4), which implies (3).

For minimality take one representative of each class in any exact
realization. Every two have positive joint weight, so the representative
ports have positive weights and distinct incident vertices. Each pair
is maximal in the support. Lemma~\ref{lem:port} now gives $n\ge2k-2$,
as attained above. This also gives the minimum order for a raw
realization of the law: an exact circuit with normalizing constant
$Z>0$ can be rescaled by multiplying all port weights by $Z^{-1/2}$,
since the signature is supported on pairs.
\end{proof}

The number of classes cannot simply be ignored in the equivalence:
\cite[Theorem~D]{yeo} gives a pair law on ten active singleton classes
satisfying the quartet inequalities but failing complete positivity.
Whether complete positivity alone suffices in general is a different
question.

\section{A countable criterion at arbitrary arity}\label{sec:mom}

The matrices in Section~\ref{sec:records} give exclusion tests. We now
consider the reverse problem of certifying that some circuit lies
inside a specified open tolerance. We use the elementary fact that
the $L^k$ norms of a bounded nonnegative function on a probability
space tend to its essential supremum; see, for example, the polynomial
optimization application in \cite[Section~2]{dl}. For comparison, Lasserre's
full-support criterion \cite[Theorem~3.2(a)]{lass} tests nonnegativity
of a continuous function $Q$ on a compact set by checking
$\int Qh^2\,d\mu\ge0$ for every polynomial $h$. Here we need only
powers of a shifted quadratic. The choice of measure lets us compute
the tests from the terminal count, without providing a list of graph
topologies as input.

\subsection{A reference distribution}
Identify $E$ with $[d]$. Choose $n=d+j$ with probability
$2^{-j-1}$ for $j=0,1,\ldots$. On $[n]$ allow all internal edges,
with one port on each of the first $d$ vertices. Choose every edge
weight, port weight and fugacity independently and uniformly on
$[0,1]$. Set
\begin{equation}\label{eq:box}
 B_n=(n+2)^n,\qquad X_S=f(S)/B_n,\qquad z=\sum_S X_S .
\end{equation}
Use $B_0=1$. We have $0\le z\le1$: each vertex specifies monomer,
port or partner, giving an injective encoding of configurations
with at most $n+2$ choices per vertex. Every configuration has
weight at most one.

\begin{lemma}\label{lem:rays}
The support of $X$ lies in the closure of the set
$\{a q:0\le a\le1,\ q\in\C_E\}$. For every $q\in\C_E$ it contains
$a q$ for some $a>0$.
\end{lemma}
\begin{proof}
Each nonzero sample normalizes to a circuit law, which proves the
first assertion. For the second, start with an arbitrary realization.
Replace each port at $v$ by a path $v-a-b$ of unit internal edges,
with two fresh vertices of fugacity zero, putting the old port at $b$
with its old weight. If absent, the port forces $ab$; if present, it
forces $va$. This preserves every signature entry and separates even
ports that originally shared a vertex. Merge parallel internal edges
by summing weights, relabel vertices, and fill missing edges with zero.

Multiply every fugacity and port weight by $\lambda>0$, and every
internal edge weight by $\lambda^2$. Every matching acquires a common
factor $\lambda^n$ since the exponent counts vertices. Taking $\lambda$
small puts the parameters in the specified box. The chosen size has
positive probability and the signature is continuous in the parameters.
Every relative neighborhood of the constructed point in the box has
positive volume, including at zero weights. Its image therefore belongs
to the support in the sense that every neighborhood of the image has
positive probability.
\end{proof}

\begin{principal}[Scalar moment criterion]\label{thm:mom}
For every probability vector $p$ on $2^{[d]}$ and $m\ge0$ integral
put
\[
 F_m(X)=1-\tfrac12\left(\sum_S(X_S-zp(S))^2-\frac{z^2}{m+1}\right).
\]
With the same distribution \eqref{eq:box} for all targets,
\begin{equation}\label{eq:test}
 p\in\overline{\C_{[d]}}
 \quad\Longleftrightarrow\quad
 \forall m\ge0\ \exists k\ge1:\quad \E[F_m(X)^k]>1 .
\end{equation}
For rational $p$ and fixed $m$, whenever such a $k$ exists it can
be certified by a finite rational calculation.
\end{principal}
\begin{proof}
At $X=0$ we have $F_m=1$. At $X=a q$ with $a>0$ and $q$ a law,
\[
 F_m(a q)=1+\tfrac12a^2\bigl(1/(m+1)-\|q-p\|_2^2\bigr).
\]
This is nonnegative on the support, since two probability vectors have
squared Euclidean distance at most two and $a\le1$. By
Lemma~\ref{lem:rays} and continuity, $F_m>1$ somewhere on the support
if and only if an exact law has $\|q-p\|_2^2<1/(m+1)$.
If so, $F_m\ge1+\epsilon$ on an event of probability $\beta>0$
for some $\epsilon>0$. The moment is at least
$\beta(1+\epsilon)^k$, eventually larger than one. Otherwise every
moment is at most one. The open tolerances shrink to zero and the two
norms induce the same topology in finite dimension. This proves
\eqref{eq:test}. The finite calculation follows from the recurrence
and tail estimate below.
\end{proof}

\subsection{Integrating copies of the matching sum}
Partitioning copies also appears in moment formulas for random
permanents \cite[Section~III]{fac}, and graph recursions occur in
hafnian moment calculations \cite[Section~IV]{eh}. Here each copy
can require a different boundary and can use monomers. We keep counts
of the sets of copies still available at each vertex.

Fix $n$ and a monomial $X_{S_1}\cdots X_{S_h}$. A term in this product
is an ordered tuple of $h$ matchings on the same weighted graph. At
vertex $v$ set $T_v=\{i:v\in S_i\}$ for $v\le d$ and $T_v=\varnothing$
otherwise. Its port weight, if present, integrates to
$1/(1+|T_v|)$. In the remaining computation vertex $v$ is available
in the copies indexed by $A_v=[h]\setminus T_v$.

Let $c_A$ count vertices with availability set $A\subseteq[h]$.
Write $R(c)$ for the integrated sum of internal completions, with
$R(0)=1$. If $c_A>0$, fix one particular vertex of type $A$, leaving
$\bar c=c-e_A$. Choose a subset $M\subseteq A$ of monomer copies
and a set partition $\pi$ of $A\setminus M$. The copies in a block
$D\in\pi$ use one common partner. Assign to each block an old partner
type $C_D\supseteq D$. Put
\[
 m_C=\#\{D:C_D=C\},\qquad
 c'=\bar c+\sum_{D\in\pi}(e_{C_D\setminus D}-e_{C_D}).
\]
Only assignments with $m_C\le\bar c_C$ are included. Write
$(s)_t=s(s-1)\cdots(s-t+1)$. Then
\begin{equation}\label{eq:rec}
 R(c)=\sum_{M,\pi,(C_D)}
 \frac{\prod_C(\bar c_C)_{m_C}}{(1+|M|)\prod_{D\in\pi}(1+|D|)}R(c').
\end{equation}
The empty partition is allowed. In particular a vertex available in
no copy simply disappears.

\begin{proposition}\label{prop:rep}
For the initial counts $c$ above,
\begin{equation}\label{eq:integral}
 \E[X_{S_1}\cdots X_{S_h}\mid n]
     =B_n^{-h}R(c)\prod_v(1+|T_v|)^{-1}.
\end{equation}
For any polynomial $P=\sum_\alpha a_\alpha X^\alpha$ the absolute
error from omitting sizes $n\ge d+J$ in its expectation is at most
$2^{-J}\sum_\alpha|a_\alpha|$.
\end{proposition}
\begin{proof}
At the fixed vertex each tuple determines a unique monomer set and a
partition by equality of partners. Distinct blocks need distinct
vertices. Among the vertices of old type $C$ there are precisely
$(\bar c_C)_{m_C}$ injections of its designated blocks. The integrated
monomer factor is $\int_0^1 t^{|M|}\,dt$; the distinct edge factors
are $\int_0^1 t^{|D|}\,dt$. No later step can use any of these variables,
since the fixed vertex has been removed. The remaining vertices of
each type are interchangeable. Induction on their total number proves
\eqref{eq:rec} and \eqref{eq:integral}. Each monomial lies in $[0,1]$
and the omitted sizes have total probability $2^{-J}$, proving the
error estimate. For rational input a strict inequality is certified
once the lower endpoint of its rational enclosure exceeds one.
\end{proof}

For fixed $h$ and graph orders through $N$, there are at most
$(N+1)^{2^h}$ count vectors, and the branching per vector is bounded
in terms of $h$. This is an arithmetic operation estimate at fixed
degree, not a complexity bound uniform in the precision. The choice of
$B_n$ keeps all samples bounded but a good large circuit can give a
very small $z$, so a large moment order may be needed. If $p$ is
rational one may enumerate pairs $(k,J)$ to witness a feasible
open tolerance. Failure up to any finite cutoff is inconclusive.
One could also enumerate rational approximants at fixed tolerance;
the benefit of \eqref{eq:rec} is that one table of mixed moments
serves all targets of the same arity.

\begin{example}
With one terminal, $p=(1/2,1/2)$, $m=2$ and $k=1$, the first eight
sizes and the monomial tail bounds give
\[
 1.00794<\E[F_2(X)]<1.01185 .
\]
For example at size one the two coordinates are independent uniforms
divided by three; their second and mixed moments are $1/27$ and
$1/36$, respectively. The supplement computes the enclosure with
rational endpoints. This illustrates a positive finite witness, not
a new realizability result for one terminal.
\end{example}

\section{Further questions}
The first open question is the value of $\varepsilon_{\V}$ in
\eqref{eq:distance}. A closest law exists in the closure; it need not
follow that a finite circuit realizes a closest law. On the lower-bound
side, \eqref{eq:gram} gives nonnegative factors, but the certificate
only uses squares. Can copositive tests improve the interval? On the
upper-bound side, Proposition~\ref{prop:opt} gives two event masses
that a better circuit cannot preserve simultaneously.

For pair laws, is complete positivity of all the matrices
\eqref{eq:rayleigh} sufficient beyond four classes?
The marked matrices restrict the same completion data in many
different ways, so a related question is whether their simultaneous
complete positivity suffices at fixed parity. In contrast,
Theorem~\ref{thm:mom} is exact at every arity, but does not bound
the number of tests needed to decide membership.

\appendix
\section{Certificate format and verification}\label{sec:replay}

This appendix specifies a way to reproduce Lemma~\ref{lem:computation}
without an optimization solver. The supplementary file
\code{lower_cert120exact.json} contains the finite witness. Its SHA-256
digest, in two consecutive halves, is
\[
 \begin{array}{l}
 \code{2f3654da670887aee48b18a2fd396e5d}\\
 \code{6ecaa4c2092e4305f2199672c481708b}.
 \end{array}
\]
The numerical search used semidefinite programming to propose $A$ and
the Gram factors. At a fixed radius, normalize $b^\tr Ab=-1$ in the
search and minimize $\eta$ subject to \eqref{eq:orbit} and the
entrywise constraints of Lemma~\ref{lem:ball}, treating each Gram
matrix as a positive semidefinite variable. Factor and round after
rescaling. A common positive increment to all entries of $A$ increases
every record coefficient by that increment times the number of
compatible input pairs. This permits small downward rounding errors
on the path side to be repaired. Both sides are rechecked after
rounding; no property of a numerical solution is assumed.

\subsection{Index conventions}
Encode $S\subseteq[8]$ by $\sum_{i\in S}2^{i-1}$. List masks in
increasing order. Permutations are as in Section~\ref{sec:lower}.
Use the least lexicographic representative of each orbit, sorting
the two indices first for symmetric matrix positions. Read orbit
tables in increasing order of representatives.

\begin{itemize}
\item \code{coeff} indexes the orbits of unordered pairs of even masks.
Each entry of \code{squares} is a mark list and a rectangular integer
array $F$. A signed pair is its two-bit mask with the indicated sign.
Columns are in increasing order in $\I_m$. To list all pairings of a
nonempty mask, pair its least bit with each other bit in turn and
recurse on the remainder. The empty mask has one pairing.
\item The $194$ coordinates, numbered from zero, are the plus masks
in increasing order, the minus basis masks in increasing order and
then the slack. The group preserves the tags and fixes the slack.
Read \code{caps} on the 487 unordered coordinate-pair orbits and use
the result only in columns with minus tag. The 19 entries of
\code{equalities} are indexed by the sorted distinct keys
$(\sigma_i,\min_{g\in G}g S_i)$, with $(0,0)$ for the slack.
\item Each pair $(a,F)$ in \code{psd} uses a four-bit mask $a$.
For a coordinate $i$, count the elements of $S_i$ in the four
two-element blocks, using the empty set for the slack. Unless each
block selected by $a$ has count one, set the expanded entry to zero.
For eligible coordinates, group by tag and the four counts, listing
keys in order of first occurrence in the coordinate list.
For each row of $F$, copy its entry for that key to coordinate $i$
with sign $(-1)^t$, where $t$ counts selected blocks whose second
element belongs to $S_i$. This is simply a compressed list of
integer vectors, not an assumption about their span.
\end{itemize}

To check the calculation directly, expand the factors, form $P$
and $N$ as in Lemma~\ref{lem:computation}, and check the indicated
entries. On the path side one can avoid orbit reduction by adding
$128[A]_\varnothing$ and subtracting all $128$ translates of each
marked coefficient. This is the approach taken in Lean. The Python
checker sums by orbit as in \eqref{eq:orbit}. There are 16,200
records before taking orbits. The certificate uses no TV subdivision:
there is one cell, denominator one, no cuts, and the cap in
\eqref{eq:caps} is one.

\subsection{Scope of formal verification}
The supplement contains Lean~4.19.0 sources with a pinned Mathlib
revision. From the \code{supplement} directory the independent
arithmetic replay and the formal audit can be run as follows:
\begin{verbatim}
python3 -B lower_exchange.py check lower_cert120exact.json
python3 -B upper_verify.py
python3 -B strongdom_generate.py --check
python3 -B capped_generate.py --check
python3 -B dual_moments.py
python3 -B scalar_moments.py
cd formal
lake exe cache get
lake build +Followup --wfail
lake env lean AuditPaperII.lean
\end{verbatim}
Within the namespace \code{Followup}, the principal entry points are:
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Claim & Lean declaration\\
\midrule
Theorem~\ref{thm:distance}, interval & \code{new_interval}\\
Exact raw equality and upper witness & \code{Small.exact_upper}\\
Path identities \eqref{eq:wind}, \eqref{eq:gram} & \code{Gram.product_eq_records}, \code{Gram.marked_evaluation}\\
Path domination & \code{StrongDom.dominance}\\
TV ball estimate & \code{Capped.Exact.quadratic_le_eta_at_mass65}\\
Proposition~\ref{prop:opt} & \code{Restricted.optimum}, \code{Restricted.restricted_minimum}\\
Lemma~\ref{lem:port} and pair lower bound & \code{port_bound}, \code{pair_port_bound}\\
Theorem~\ref{thm:quartet}, equivalences & \code{Quartet.rankTwo_criterion}\\
Minimum order in Theorem~\ref{thm:quartet} & \code{Quartet.least_order}\\
Theorem~\ref{thm:mom}, abstract tests & \code{Recursion.moment_iff}, \code{Recursion.sampled_iff}\\
\bottomrule
\end{tabular}
\end{center}
The distance proof starts from matching sums and ends at the infimum
defined in \cite{yeo}. Its finite checks use \code{native_decide},
so its axiom report includes \code{Lean.ofReduceBool} in addition to
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The graph identities, smaller witness, restricted minimum, quartet
criterion, port bound and abstract moment results use only the latter
three. The generators compare the embedded integer arrays with the
JSON outside Lean. The abstract moment theorems include existence of
an appropriate measure and a theorem for samples meeting every
realizable direction. The particular continuous boxes,
\eqref{eq:rec}--\eqref{eq:integral}, and their integration are
mathematical arguments here; the Python examples check small instances.
The limit passage for the entire completely positive record table is
given in the text. Lean proves the requisite inequalities on limits
directly by continuity. No optimality
of the numerical search is used.

\section*{Use of AI tools}
OpenAI ChatGPT and Codex, including GPT-6.2 Sol and GPT-6.3 Astra,
assisted with the mathematical arguments, certificate search,
programming, Lean formalization, literature review and drafting.

\end{document}